\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,xcolor,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[width=154mm,height=235mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 100 — Can Local Moves Connect Equal-Sum Partitions? PSPACE-Completeness and the Power of a Reference Loop},pdfsubject={Complex Geometry of Integers},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Ham}{\operatorname{Ham}}
\newcommand{\Sol}{\operatorname{Sol}}
\newcommand{\Part}{\mathcal P}
\newcommand{\Fac}{\mathcal F}
\newcommand{\pspace}{\mathsf{PSPACE}}
\newcommand{\sharpP}{\#\mathsf{P}}
\newcommand{\NP}{\mathsf{NP}}
\numberwithin{equation}{section}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\IP}{\operatorname{IP}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cB}{\mathcal B}
\newcommand{\un}{\mathcal U}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}

\newcommand{\dd}{\mathrm d}

\newcommand{\clog}{\log_2}
\title[CGI 100 --- Local moves and reference loops]{CGI 100 --- Can Local Moves Connect\\
Equal-Sum Partitions?\\
PSPACE-Completeness and\\
the Power of a Reference Loop}
\author{Rui Hao}
\date{2 January 2027}
\dedicatory{\upshape This is the hundredth paper in the series \emph{Complex Geometry of Integers}.}
\subjclass[2020]{68Q17, 05A18, 68Q25, 34M35, 68R15}
\keywords{Equal-sum partition, reconfiguration, communication complexity, power sums, monodromy, necklace factorization}
\begin{document}
\begin{abstract}
We construct a set of distinct positive integers whose equal-sum
partitions correspond bijectively to the solutions of a given binary
constraint system. For two distinct solutions the number of parts
that change is one plus their Hamming distance.
This proves PSPACE-completeness of reachability under recombination of
at most $k$ whole parts for each fixed $k\ge2$, even for unary integers
in an arbitrarily narrow relative interval.

A specialization to two cycles separates feasibility from several forms
of global observation. On fixed cycles, feasible and infeasible inputs
can agree on rank-weighted moments and joint residue tables. On variable
cycles, feasibility computes inner product modulo two. We query this
family through the terminal transport matrix of a fixed triangular
connection. For $n$ variables, with at most $\kappa\ge1$ reference loops and $\gamma$
binary decisions by individual ranks per query, and a local winding
rule in each segment conditional on the decisions, the bounded-error
query complexity is $\Theta(\max\{1,n/(\gamma+(\kappa+1)\log n)\})$
in the stated absolute-error range. Without references it is
$\Theta(n/\log n)$ for every control budget. A single reference at a
fixed position suffices for one query with $(n-6)/3$ decisions. This observation bound concerns
hidden inputs and counts matrix replies. We account separately for path length and output size. An appendix realizes the partition metric by binary
necklace factorizations with equal local profiles.
\end{abstract}
\maketitle
\section{Repartitioning whole parts}
\subsection*{Adding one can disconnect two partitions}
We allow a move to redistribute the elements of at most two parts.
The parts must keep their common sum, but their sizes may change.
Partition the nine integers from $3$ to $11$ into three parts of sum $21$.
Each row below gives a partition. The bold part survives from the preceding row.
\[
\begin{array}{c@{\qquad}lll}
 A&\{3,7,11\}&\{4,8,9\}&\{5,6,10\}\\
  &\{3,5,6,7\}&\mathbf{\{4,8,9\}}&\{10,11\}\\
  &\{3,4,6,8\}&\{5,7,9\}&\mathbf{\{10,11\}}\\
 B&\{3,8,10\}&\mathbf{\{5,7,9\}}&\{4,6,11\}
\end{array}
\]
The intermediate part $\{10,11\}$ makes the transition possible.
Add one to every integer. The translated endpoints are still feasible,
now with common sum $24$, but the two largest entries sum to just $23$.
Both intermediate states have disappeared. In fact no path remains.

\smallskip
\noindent\textbf{Translation threshold.}
Translate the displayed endpoints by an integer $h\ge-2$ so that the
entries remain positive. The minimum number of two-part moves is three
for $-2\le h\le 0$. For every $h\ge1$ the endpoints are disconnected.

\begin{proof}
Every part at the first endpoint meets every part at the last in exactly
one element, and this persists under translation. There is no common
part. A two-step path would require a partition containing a part from
each endpoint, which is impossible since those parts intersect.

For $-2\le h\le0$ the pair $\{10+2h,11+h\}$ lies in the translated
set and sums to $21+3h$. At either endpoint the pair misses at least
one whole part. Retain such a part, use the pair as a second part, and
put the remaining four elements in the third. This is a valid neighbor
of that endpoint. The two neighbors share the pair, giving a three-step
path.

For $h\ge1$ the largest pair has sum $21+2h<21+3h$. Every part must
therefore have at least three elements, hence exactly three. Subtracting
$2+h$ from each element gives triples of sum $15$ on $\{1,\ldots,9\}$.
The triple through $1$ is either $\{1,5,9\}$ or $\{1,6,8\}$.
In the first case the triple through $2$ must be $\{2,6,7\}$,
and in the second it must be $\{2,4,9\}$. The remaining triple is
forced. Thus the endpoints are the only feasible partitions and
share no part.
\end{proof}

The ratio of the largest to the smallest entry is $1+8/(3+h)$.
Consequently this obstruction persists in arbitrarily narrow relative
intervals, even for nine consecutive integers.

\subsection*{The same statistics, four partitions or none}
Consider two increasing lists of $26{,}934$ distinct positive integers
each. They differ in just $72$ positions. The sums of the first,
second and third powers agree. For every modulus from $2$ through
$12$, even the joint frequencies of the rank and the value modulo
that integer agree. Yet one list admits exactly four equal-sum
partitions into $67$ parts and the other admits none. At modulus $13$,
the number of ranks divisible by $13$ whose values are congruent to
$5$ is two in the feasible list and five in the infeasible list.
Section~\ref{s:checks} gives the construction and the certificates.

The first example concerns paths between given solutions. The second
concerns detecting the existence of a solution from limited information.
We study both questions using the same encoding. In the observation
problem of Section~\ref{s:model}, the wiring of the cycles varies and
the observer sees a single matrix at the end of each path.

\subsection*{Moves and reachability}
Let $S$ be a finite nonempty set of distinct positive integers and
let $b\ge2$. Write $\Part(S,b)$ for the unordered partitions of
$S$ into $b$ nonempty parts of equal sum. For $P,Q\in\Part(S,b)$ put
\[
 \dist(P,Q)=b-|P\cap Q|.
\]
A move of radius $k$ replaces at most $k$ parts by the same number
of parts of the same sum on their union. Equivalently it goes between
partitions at distance at most $k$. A move can redistribute arbitrarily
many elements of the selected parts. Radius two is the first
nontrivial case.

\begin{theorem}\label{t:main}
Fix an integer $k\ge2$ and a real number $\eta>0$. Given $S,b$ and
two feasible partitions, deciding whether moves of radius $k$
connect them is $\pspace$-complete. Hardness holds simultaneously
under the following restrictions.
\begin{enumerate}
\item The numbers are given in unary and
$\max S\le(1+\eta)\min S$.
\item Every feasible partition has all parts of the same cardinality.
\end{enumerate}
Under these restrictions deciding existence is $\NP$-complete and
counting feasible partitions is $\sharpP$-complete under parsimonious
reductions.
\end{theorem}

The input includes $b$. The restrictions describe the image of the reductions. The algorithms for membership also work without these promises. The proof will realize
the full configuration space, including every possible intermediate
state. In particular the two-part moves arising in the proof cannot
bypass a constraint by choosing a different redistribution of the
same elements.

\subsection{An exact representation}
A binary constraint system has variables $1,\ldots,n$ with finite
nonempty domains, $n\ge1$. An \emph{option} is a variable together
with one of its values. A conflict is an unordered forbidden pair
of options of different variables. A solution chooses one option
per variable with no conflict. Let $\Sol$ be the set of solutions,
and let $\Delta$ be the maximum number of conflicts containing any
one option. We use Hamming distance on the variables.

\begin{theorem}\label{t:rep}
For every such system and every fixed $\eta>0$ one can construct
a set $S$ as in Theorem~\ref{t:main} and a bijection
$\Phi:\Sol\to\Part(S,n+1)$ such that
\begin{equation}\label{eq:dist}
 \dist(\Phi(x),\Phi(y))=1+\Ham(x,y)\qquad(x\ne y).
\end{equation}
For bounded $\Delta$ the construction, including the unary output,
and both directions of the bijection take polynomial time.
\end{theorem}

There are $n$ parts recording the choices and one part containing
the unused elements. The latter changes whenever any variable
changes. We enforce the roles of the parts by their contents, so
that passing to unordered partitions introduces no multiplicity.
Section~\ref{s:binary} transfers the metric to a single binary
necklace with a common substring count vector for all its atoms.

\subsection{Observing a hidden partition instance}
The same encoding has a useful feature when the constraint graph consists
of two cycles. Each variable has two scalar selectors in known ranks.
Changing an edge label changes their values but preserves their sum.
We exploit this fact in two different families. The variable count is
$n$, the list has $6(n+1)^2$ entries, and its unary length is
$\Theta(n^{75})$.

For fixed cycles, one feasible and one infeasible list agree on all
$\sum_r r^a s_r^j$ with $a+3j\le3d$ and on the entire joint frequency
tables of $(r\bmod q,s_r\bmod q)$ for $2\le q\le Q$. Both $d$ and $Q$
can reach order $\sqrt{n/\log n}$. We also give a uniform construction
at smaller orders which preserves moments inside each residue cell.

For variable cycles, one binary string specifies internal edge labels and
another specifies the wiring. Every rank of the list depends on at most
one string. Feasibility is equivalent to a zero inner product modulo two.
This provides a communication lower bound for additive observations.
A direct scan of the list recovers both strings efficiently. All query
bounds concern the experiment in which the list is hidden and an
observer receives only the specified replies.

Our main observation result concerns paths in a fixed rank-three
differential system. Each visit to an input integer is a based loop.
The observer receives one approximate matrix for the whole word.
A reference loop visits a fixed small integer. Let $\kappa$ be the allowed
number of such visits and $\gamma$ the budget for binary decisions by
individual ranks that may change the placement of other ranks across
references. With the contracts in Section~\ref{s:model}, the worst-case
randomized query complexity for $\kappa\ge1$ is
\[
 \Theta\left(\max\left\{1,\frac{n}{\gamma+(\kappa+1)\log n}\right\}\right).
\]
With no reference the complexity is $\Theta(n/\log n)$.
The crucial distinction is which part of a path has to be determined
locally. Requiring each rank to choose its net winding separately in
each segment gives the case $\gamma=0$. Keeping even the entire signed
stream of each rank fixed as a function of its own value still permits
a one-query algorithm if sufficiently many single-rank decisions may
move instructions across one reference. The reference can have a fixed
ordinal in a word of fixed length. This bound counts matrix replies.
For $n=3(t+2)$, the one-query construction uses $t$ decisions. On
the all-ones input, the integer part of a single fixed-point matrix
entry requires $\Omega(t)$ bits. Section~\ref{s:cost} gives the
separate costs of generating the rule, following the path and
decoding the reply.

\subsection{Connections with earlier work}
Recombination of connected districts with size bounds has been
studied by Akitaya, Korman, Korten, Souvaine and T\'oth~\cite{AKKST}.
Our moves allow any choice of parts and require exact numerical balance.
Cardinal, Demaine, Eppstein, Hearn and Winslow
\cite[Theorem~3.3]{CDEHW} prove strong $\pspace$-completeness for
transforming fixed-sum subsets by changing at most three items.
Here every item stays in a partition and the bound applies to whole parts.
Kam, Kamali, Miller and Nishimura~\cite{KKMN} study repacking by single
item transfers subject to capacity bounds. Hoory and Kotlar~\cite{HK} study feasibility for consecutive integers
with prescribed part sizes. Here the input may be an arbitrary set
of distinct integers. The existence and counting bounds of Theorem~\ref{t:main}
also follow from the strong ASP-completeness of 3-Partition with
Distinct Integers~\cite[Theorem~3]{DHL}. Indeed, for a fixed $\eta>0$,
add to every entry an integer multiple of the total sum with multiplier
greater than $1+1/\eta$. This preserves triple partitions bijectively,
forces every part to contain at least three entries and brings the
ratio of the extreme values below $1+\eta$. Since the mean part size
is three, every part has size three. In this setting every two-part
move is trivial. Each new triple takes at least two entries from one
old triple, and the sum determines the third entry uniquely.
Our reduction controls the distances among all solutions and permits
nontrivial moves even at radius two.

The external hardness input
to our reachability reduction is Wrochna's fixed-digraph word theorem~\cite[Theorem~3]{W}.

Vanishing of a polynomial with coefficients in $\{-1,0,1\}$ at one
is a classical form of the equal-powers problem, studied in particular
in the theory of restricted-coefficient polynomials~\cite{BEK}.
We use the elementary counting argument with additional residue
constraints and transfer it to a change of feasibility. Our communication
argument uses the standard rectangle bound for inner product
\cite{RY}. Its application to matrix replies requires a uniform
approximation for entire ordered products, including inverse loops.

The divisor kernel and the triangular connection come from the
complex geometry of integers~\cite{H6,H39}. Section~\ref{s:remote}
specifies the shift, access paths and frame used here. A different
experiment in~\cite{H13} uses ranks of combinations of local matrices
and commutators at several relative base points. Here all paths start
at one fixed base point and only the terminal matrix is returned.

For the least cyclic shuffle, Theorem~1.3 of~\cite{H80} counts
factorizations sharing a multiset of local profiles. The catenary degree
uses the full space. Lemma~4.2 there allocates blocks to groups while
keeping the product fixed. In~\cite[Theorem~1.1 and \S3]{H83}, two
products with equal local counts have different catenary degrees.
Block partitions also give an isometry after the shortest factorization
of each product is removed. Appendix~\ref{s:binary} fixes one product
and a number of atoms. It identifies all factorizations whose atoms
share a profile with partitions of prescribed part size and sum.
\section{Encoding all feasible partitions}\label{s:encode}
\subsection{Forcing a prescribed multiset}
We use the following elementary construction, including its size
bound for unary encodings.
\begin{lemma}\label{l:power}
For positive integers $h,L$ one can assign distinct positive
integers $c_i$ to $1\le i\le L$ so that the sum of any $h$ of them,
with repetition allowed, determines the multiset of indices. For
fixed $h$ the largest integer is polynomial in $L$.
\end{lemma}
\begin{proof}
Set $B=1+hL^h$ and $c_i=\sum_{j=1}^h i^jB^{j-1}$. There is no
carry in a sum of $h$ terms. Newton's identities recover the
elementary symmetric functions from the first $h$ power sums and
hence recover the monic polynomial with the indices as roots.
\end{proof}

\subsection{Items and targets}
Take $h=\Delta+1$. For each conflict create one item, called a
token, available to its two options. Add private tokens for each
option $o$ until its set $E_o$ of tokens has size $h$. Every option
has at least one private token. For distinct options, their sets
intersect exactly when they conflict. Create a selector item for
each option, and one extra selector indexed by $0$.

These tokens and selectors are the ordinary items. Include also
$(n+1)(h+1)$ unused tokens, belonging to no $E_o$. If $M$ is the
resulting number of ordinary items, put
\begin{equation}\label{eq:counts}
 m=M-n(h+1),\qquad q=m-h-1 .
\end{equation}
Thus $q\ge1$. Index all tokens consecutively and assign the
integers of Lemma~\ref{l:power}, using their total count for $L$.
Write $C_o=\sum_{i\in E_o}c_i$ and $D=1+\sum_o C_o$.
For each variable $v=1,\ldots,n$ introduce $q$ further items
indexed by $(v,j)$, $1\le j\le q$, called fillers.
The following six coordinates give each item its weight vector.
\[
\begin{array}{ll}
\text{token } i                         &(0,0,0,0,0,c_i)\\
\text{selector for option }o\text{ of }v &(0,0,0,1,v,D-C_o)\\
\text{extra selector}                    &(0,0,0,1,0,D)\\
\text{filler }(v,j)                      &(1,v,v^2,0,0,j).
\end{array}
\]
All vectors are distinct. In particular the token sets of options
at one variable are distinct, so their sums are distinct.

Let $U$ be the total of these vectors and set
\begin{equation}\label{eq:tag}
 t_v=\big(q,qv,qv^2,1,v,D+q(q+1)/2\big),\qquad
 t_0=U-\sum_{v=1}^n t_v .
\end{equation}
The first three entries of $t_0$ are zero. Its fourth and fifth are
nonnegative because every domain is nonempty. If $a$ is the number
of options, its last coordinate is
\[
 \sum_{i=1}^L c_i+(a+1-n)D-\sum_o C_o>0.
\]
The extra selector makes this inequality hold even when no solution
exists. In particular all $t_v$, $0\le v\le n$, lie between $0$
and $U$ coordinatewise.

Prepend a zero coordinate to every item so far. Add $n+1$ items
called anchors, with vectors $(1,U-t_v)$ for $0\le v\le n$.
The anchors are distinct by the first two entries of \eqref{eq:tag}
and $q>0$. There are $(n+1)(m+1)$ items in all, since
$M+nq=(n+1)m$. Their total weight vector is $(n+1)(1,U)$.

\subsection{A single equality}
Take $B'=1+(n+1)\max\{1,U_1,\ldots,U_6\}$, one more than the largest
coordinate of the total vector. Interpret each seven-entry vector as the digits of an
integer in this base, using one fixed order. Denote the sum of
these integers by $R$. Add the same integer $K$ to every one,
where
\[
 K>R,\qquad K>R/\eta .
\]
For a fixed $\eta$ it suffices to choose a fixed integer multiple
of $R+1$ satisfying these inequalities. The resulting positive
integers are distinct and have the required ratio.

In an equal-sum partition into $n+1$ parts each part has $m+1$
items. Indeed its sum has quotient $m+1$ upon division by $K$,
since its sum before the shift is at most $R<K$. There are no
carries before the shift. Hence equality of sums is equivalent to
having $m+1$ items and vector sum $(1,U)$ in each part. This
argument uses the prescribed number of parts also when the
constraint system has no solution.

\subsection{Recovering the choices}
Each part contains exactly one anchor. Name the part by its
anchor index. In part $v>0$, the $m$ other items must sum to
$t_v$. The first three entries force $q$ fillers whose indices
$u_1,\ldots,u_q$ satisfy
\[
  \sum_{j=1}^q (u_j-v)^2=qv^2-2v(qv)+qv^2=0 .
\]
Thus all $q$ fillers of $v$ occur there. Entries four and five
force one selector, for an option $o$ of $v$. The remaining
$h=m-q-1$ items are tokens and the last coordinate forces their
sum to equal $C_o$. By Lemma~\ref{l:power} they are precisely
$E_o$. Disjointness of parts rules out every conflict.

Conversely, a solution prescribes these $n$ disjoint parts. All
leftover items go into part $0$, which has the required size and
sum by subtraction. This is the unique extension, including the
placement of every unused token. Distinct solutions change exactly
the active parts at variables on which they differ. Part $0$ also
changes since it contains the complementary set of selectors.
The distinct anchors rule out any further common parts under
unordered comparison. This proves \eqref{eq:dist}.

All item counts are polynomial in the explicit constraint list.
For bounded $\Delta$, the power-sum integers have polynomial
magnitude and the final packing uses seven digits. Consequently
the total unary length is polynomial. Identifying the anchors and
reading their selectors recovers a solution in polynomial time.
This completes the proof of Theorem~\ref{t:rep}.

\section{Moves, complexity and finite graphs}
\begin{proof}[Proof of Theorem~\ref{t:main}]
By Wrochna's theorem \cite[Theorem 3]{W}, there exists a fixed
finite digraph $H$ for which the following problem is
$\pspace$-complete. An $H$-word is a word in the vertices of $H$
whose consecutive pairs are arcs. Given two $H$-words of the same
length, one asks whether they can be joined by single-letter
changes through $H$-words.

For radius $k$ give each position $k-1$ copies of a variable with
domain $V(H)$. Consecutive copies within a position must agree,
and the first copies of successive positions must form an arc.
Each constraint forbids some pairs of options. The conflict degree
is bounded by a constant since the digraph is fixed and each
variable has at most four neighbors. Solutions are in bijection
with $H$-words. Words differing in $r>0$ positions give partitions
at distance
\begin{equation}\label{eq:clones}
 1+(k-1)r .
\end{equation}
This is at most $k$ precisely for $r=1$. Theorem~\ref{t:rep}
therefore gives a polynomial reduction preserving the entire move
graph and the two given vertices. For membership, store the
current partition and guess the next one in canonical order,
checking sums and common parts. There are at most $b^{|S|}$
partitions, so a counter of polynomial bit length bounds the search
for a simple path. Nondeterministic polynomial space equals
$\pspace$.

For counting, start with a Boolean formula in $3$-CNF. Use a
separate Boolean variable for each occurrence of an original
variable. Link the occurrences of that variable by a path of
equality constraints, keeping one Boolean variable also for each
unused variable. Introduce one variable per clause, with domain
the tuples of truth values of the occurrences that satisfy that
clause, taking the literal signs into account. Its value must
agree coordinatewise with the corresponding Boolean variables.
The domains and the number of neighbors are bounded. Every
satisfying assignment extends in exactly one way, and conversely.
Together with Theorem~\ref{t:rep} this is a parsimonious reduction
from counting satisfying assignments of $3$-CNF formulas. Recall
that the usual reduction from counting accepting witnesses uses
one variable for each gate of a Boolean verification circuit,
enforces each gate by equivalence clauses of width at most three
and fixes the output to true. Each accepted witness has a unique
extension. Thus counting is $\sharpP$-hard and existence is
$\NP$-hard. A partition has a unique encoding with the entries of
each part sorted and the parts sorted by least entry. Testing
that encoding is polynomial, which gives both upper bounds.
\end{proof}

\begin{corollary}\label{c:finite}
Every finite nonempty simple graph occurs as the full graph of
moves of some radius on equal-sum partitions of distinct positive
integers. For maximum degree $D_0$ one may take radius
$2\max(1,D_0)$.
\end{corollary}
\begin{proof}
Put $r=\max(1,D_0)$. Give each vertex the set of its incident
edges and add private symbols to make its set have size $r$.
For every symbol introduce a bit indicating membership in the
set of a single chosen vertex. One further variable chooses the
vertex, with binary constraints forcing all the bits. Two distinct
solutions differ on the vertex variable and on the symmetric
difference of the sets. By \eqref{eq:dist} adjacent vertices give
distance $2r$ and nonadjacent ones give $2r+2$.
\end{proof}

The conflict degree in this corollary may grow. We make no claim
of polynomial unary size for this particular representation of
arbitrary graphs.

\section{Two cycles and the order of the integers}\label{s:cycles}

Let a permutation of $1,\ldots,n$ consist of two cycles, each of
length at least three. Give each variable a bit $z_v$. The outgoing
edge $u\to v$ carries a sign $\sigma_u$ and enforces
$z_v=z_u\oplus\sigma_u$. Each option conflicts with two others.
A cycle has two solutions if its signs sum to zero modulo two
and no solution otherwise. The two-cycle system therefore has
either four solutions or none. In the rest of the paper, the
word \emph{feasible} refers to existence of an equal-sum partition
with the prescribed part count.

\subsection{A public choice of all packing parameters}
Apply Theorem~\ref{t:rep} with $h=3$. Number conflicts by their
sources. Token $2u-1+j$ belongs to $(u,j)$ and
$(v,1\oplus j\oplus\sigma_u)$. The private token of $(v,j)$
is $2n+2v-1+j$. After the $4(n+1)$ unused tokens have been added,
\[
 L=8n+4,\quad B=1+3L^3,\quad c_i=i+Bi^2+B^2i^3 .
\]
Write $C_{v,j}$ for the sum of the three token weights of option
$(v,j)$. The common parameters in \eqref{eq:counts} are
\[
 D=1+\sum_{v,j}C_{v,j}=1+2\sum_{i=1}^{2n}c_i+
          \sum_{i=2n+1}^{4n}c_i,\qquad m=6n+5,\quad f:=q=6n+1.
\]
We reserve $q$ from now on for a residue modulus. Use the digit order
of Section~\ref{s:encode}, most significant digit first, with the
following base, total and shift. Brackets denote positional evaluation.
\begin{equation}\label{eq:params}
 P=1+(n+1)\max(1,U_1,\ldots,U_6),\quad
 R=(n+1)[1,U]_P,\qquad K=101(R+1).
\end{equation}
Here $U$ is the six-coordinate sum before the anchors are introduced.
All of $U$ is public. For instance the last coordinate is
$\sum_{i=1}^L c_i+2nD+1+nf(f+1)/2$. Neither the signs nor the
permutation enter any of these parameters.

\begin{lemma}\label{l:ranks}
Let $s_1<\cdots<s_M$ be the resulting list. In this specialization
$M$ denotes the final item count. We have
\[
 M=6(n+1)^2,\qquad K<s_r<2K,\qquad K=\Theta(n^{73}),\qquad
 \un:=MK+R=\Theta(n^{75}).
\]
The binary length is $\Theta(n^2\log n)$. At an edge $u\to v$, the
selector for bit $\xi$ has rank $L+2v+1-\xi$ and value
\begin{equation}\label{eq:single}
 K+P^2+vP+D
 -c_{2u-1+(1\oplus\sigma_u\oplus\xi)}
 -c_{2v-1+\xi}-c_{2n+2v-1+\xi}.
\end{equation}
Its rank and value alone determine $u$ and $\sigma_u$. Exactly one
selector at $v$ is even. For fixed $\sigma_u$ the rank of the even
selector is independent of $u$.
\end{lemma}

\begin{proof}
There are $(n+1)(m+1)$ items. The orders of $c_L,D,U_6,P$ are,
respectively, $n^9,n^{10},n^{11},n^{12}$. For the sum estimates use
indices in a fixed positive fraction of the appropriate range for
the lower bounds. Each of the first five coordinates of $U$ is
$O(n^4)$. The leading digit in \eqref{eq:params} gives
$R=\Theta(nP^6)$. Every unshifted item is positive and less than $R$.
Adding a separator per item and encoding the part count leaves the
order of the unary length unchanged.

The digit order places the tokens first, then the extra selector,
the selector pairs ordered by $v$, the fillers, and the anchors.
The difference $c_{i+1}-c_i$ increases strictly with $i$.
The increase at the private token alone exceeds any change of
incoming token, so $\xi=1$ gives the smaller selector. This proves
the ranks and \eqref{eq:single}. Subtract the two known token
contributions from the complement in the last digit. The remaining
token has a unique index recording the predecessor and the forbidden
bit at that predecessor. Finally $B$ is odd and $c_i\equiv i\bmod2$.
The two tokens indexed by $v$ have the same parity and the incoming
index changes parity when $\xi$ changes. Its parity has no dependence
on $u$.
\end{proof}

The sign changes considered below are thus changes to entries at
specified sorted ranks. All statements concern the original integers,
with no auxiliary labels in the input.

\section{What moment and residue data can miss}\label{s:mom}

Fix the cycles $(1,2,3)$ and $(4,5,\ldots,n)$. Define
\[
 M_{a,j}(S)=\sum_{r=1}^M r^a s_r^j,\qquad
 H_q(S;u,v)=\#\{r:r\equiv u,\ s_r\equiv v\pmod q\}.
\]
Here and below both exponents are nonnegative integers, and both
congruences in a cell use the same modulus.

\begin{theorem}\label{t:mom}
Let $N=1+\lfloor(n-3)/2\rfloor$, $d\ge1$ and $Q\ge2$. If
\begin{equation}\label{eq:pigeon}
 N>\sum_{i=0}^{3d-2}\clog(1+N^{i+1})+
       \sum_{q=2}^Q q\clog(N+1),
\end{equation}
two lists have identical $M_{a,j}$ for $a+3j\le3d$ and identical
tables $H_q$ for $2\le q\le Q$, yet one has four partitions
and the other has none. Both $d$ and $Q$ can simultaneously be
$\Omega(\sqrt{n/\log n})$, or equivalently
$\Omega(\un^{1/150}/\sqrt{\log\un})$.
\end{theorem}

\begin{proof}
Consider an incoming sign at $v=3$ or $5\le v\le n$.
Its predecessor is $v-1$. With $r=L+2v$, put
\begin{align*}
 X&=K+P^2+vP+D-c_{2v-3}-c_{2v-1}-c_{2n+2v-1},\\
 \delta&=c_{2v-2}-c_{2v-3},\qquad
 \alpha=c_{2v}-c_{2v-1}+c_{2n+2v}-c_{2n+2v-1}.
\end{align*}
Changing the sign from zero to one changes the ordered pair at
$r,r+1$ from $(X-\alpha,X-\delta)$ to $(X-\alpha-\delta,X)$.
The change in $M_{a,j}$ for $j\ge1$ is
\begin{align*}
 D_j&=X^j+(X-\alpha-\delta)^j-(X-\alpha)^j-(X-\delta)^j,\\
 D_{a,j}&=r^aD_j+\big((r+1)^a-r^a\big)\big(X^j-(X-\delta)^j\big).
\end{align*}
Here the first line is the change for $a=0$. The degrees of
$X,\alpha,\delta$ as polynomials in $v$ are at most $3,2,2$.
Each surviving term of $D_j$ contains both $\alpha$ and $\delta$.
Consequently $\deg D_{a,j}\le a+3j-2$, including $a=0$ when the
second term vanishes. For $j=0$ there is no change.

Record for every subset of $\{0,\ldots,N-1\}$ its power sums through
order $3d-2$ (order zero means cardinality), together with the counts
in every index class modulo each $q$ under consideration. The number
of possible records is less than $2^N$ by \eqref{eq:pigeon}. Take a
collision, delete the intersection, and subtract the smallest
remaining index from both sets. Translation preserves equality of
power sums by the binomial theorem, and permutes the residue classes.
The resulting sets $A,B'$ are disjoint, nonempty, have equal size,
and exactly one contains zero.

Start with all signs zero. On the two inputs change the incoming signs
at $v=3+2i$ for $i$ in $A$ and $B'$, respectively. If their common
size is odd, flip also the incoming sign at $4$ on both inputs.
The overall parity is even in each system. The first cycle has
different parities because only index zero affects it. Thus both cycles
are even on one input and odd on the other. The common flip at $4$
cancels in all differences. The degree bound proves moment matching.
Each of the two ranks and each old and new value is an integer
polynomial in $i$. For each $q$ the change to the entire table depends
only on $i\bmod q$, proving equality of the tables. Finally the right
side of \eqref{eq:pigeon} is $O((d^2+Q^2)\log n)$. Choose sufficiently
small positive constants in the two orders asserted.
\end{proof}

Thus arbitrary repeated or adaptive inspection of these statistics
cannot distinguish this pair. A moment uses
$O((1+a+j)\log n)$ bits, and a joint table has $q^2$ count cells.
The counting argument alone gives no efficient search for the collision.

\begin{theorem}\label{t:construct}
For all sufficiently large $n$, a deterministic algorithm, polynomial
in $n$, constructs a four-solution and a zero-solution list agreeing on every
residue-restricted mixed moment
\begin{equation}\label{eq:cells}
 \sum_{\substack{r\equiv u\pmod q\\s_r\equiv v\pmod q}} r^a s_r^j
 \qquad (1\le q\le Q,\ a+3j\le3d).
\end{equation}
All cells are included. With $T=\log n/\log\log n$, one may take
$d=\Omega(T^{3/2})$ and $Q=\Omega(T)$.
\end{theorem}

\begin{proof}
Let $l=\lfloor\clog n\rfloor$ and maximize $s$ under
$\prod_{i=1}^s(1+l^i)<2^l$. Taking logarithms gives
$s=\Theta(\sqrt{l/\log l})$. Enumerate the $2^l\le n$ subsets of
$\{0,\ldots,l-1\}$, recording powers through $s-1$. Each record uses
$O(l)$ bits. Sort to find a collision and normalize as above.
Taking the difference of indicator functions in the appropriate order gives
\[
 F(z)=\sum_{i=0}^{l-1}f_i z^i,\qquad f_i\in\{-1,0,1\},\quad
 f_0=1,\qquad (1-z)^s\mid F(z).
\]
The derivatives at one vanish because falling factorials are linear
combinations of ordinary powers.

Maximize $Q$ with $(Q!)^4\le n$ and set $D_0=2Q!$. The bounds
$(Q/2)^{\lfloor Q/2\rfloor}\le Q!\le Q^Q$ imply $Q=\Theta(T)$.
Maximize $h_0$ with $D_0 l^{h_0}\le n-3$. Since $D_0\le2n^{1/4}$,
$h_0=\Theta(T)$. Form
\[
 G(z)=\prod_{i=0}^{h_0-1}F(z^{l^i}),\qquad
 d=\left\lfloor(sh_0-1)/3\right\rfloor .
\]
Uniqueness of base-$l$ digits keeps the coefficients in $\{-1,0,1\}$
and the degree below $l^{h_0}$. The zero at one has order at least
$sh_0$. Use the two signs of the coefficients at index $i$ to choose
the incoming flips at $3+D_0i$ on the two inputs, with the same parity
correction at $4$. All selected ranks are valid. For a fixed $q\le Q$,
the step is a multiple of $q$. For each of the two slots, the old and
new cell indicators are separately constant in $i$. Thus the change
in a cell sum has degree at most $a+3j<sh_0$ even without a
second-difference cancellation. All such sums agree. Digit expansion,
assignment of signs and writing even the complete unary lists are
polynomial in $n$.
\end{proof}

\section{Variable wiring and the communication argument}\label{s:ip}

\subsection{A family with separated ranks}
Take $x,y\in\{0,1\}^t$ with $t\ge1$ and put $n=3(t+2)$.
For $0\le i\le t+1$ make a directed path through
\[
 a_i=3i+1,\qquad b_i=3i+2,\qquad c_i'=3i+3
\]
in this order. We call these paths triples. Join triple $0$ and
the triples with $y_i=1$ in increasing order to make the first cycle.
Join triple $t+1$ and the remaining triples in decreasing order to
make the second. In either case close the last triple back to the
first. Put signs $0,x_1,\ldots,x_t,\bigoplus_i x_i$ on the edges
$a_i\to b_i$ in index order. All other signs are zero. Write
$S(x,y)$ for the list of Section~\ref{s:cycles} with this wiring.

\begin{lemma}\label{l:ip}
Feasibility of $S(x,y)$ is equivalent to
$\IP(x,y):=\bigoplus_{i=1}^t x_i y_i=0$. Each rank is a function of
$x$ alone, of $y$ alone, or constant, with this classification public.
For each $1\le i\le t$, the bit $x_i$ can be read at the even selector
of $b_i$, and $y_i$ at the even selector of $a_i$.
\end{lemma}
\begin{proof}
The parity of the first cycle is $\IP(x,y)$. The total parity is zero
by the final sign. Both cycles are present even for constant $y$.
Formula~\eqref{eq:single} depends only on the incoming edge and its
sign. At $b_i$ the predecessor is fixed. At $a_i$ its sign is fixed
and its predecessor $u$ is in an earlier triple precisely if $y_i=1$.
Indeed the special initial triples $0$ and $t+1$ prevent wrap-around
at each tested triple. The predicate $u<a_i$ is therefore sufficient.
Selectors at the third vertices and the other item types are constant.
At $a_i$ the rank of the even selector is public. At $b_i$ each of
the two ranks can apply its own parity test so exactly one is active.
\end{proof}

\subsection{The communication estimate}
Consider a protocol with two parties holding $x$ and $y$.
Both may use common random bits. They exchange bits governed by a
binary protocol tree, whose leaves provide an answer. Silence, an
unannounced stopping time or a choice of sender cannot convey information.
The following version of the inner-product argument will be used both
for exact sums and for approximate matrices.

\begin{lemma}\label{l:comm}
For worst-case error $\varepsilon<1/2$, any such protocol deciding
feasibility on $S(x,y)$ has worst-case cost $d_{\rm bit}$ satisfying
\begin{equation}\label{eq:comm}
 d_{\rm bit}\ \ge\ t+2\clog(1-2\varepsilon).
\end{equation}
\end{lemma}
\begin{proof}
Fix coins for which the average error under independent uniform inputs
is at most $\varepsilon$. At a fixed binary transcript the set of
consistent inputs is a rectangle $X\times Y$. This holds at the root.
The next message is a function of the previous messages and the
sender's input, so its value restricts one side alone. Induction proves
the assertion even when the sender is selected by the transcript.

Put $H_{xy}=(-1)^{\IP(x,y)}$. Orthogonality of two distinct rows follows
by pairing columns differing at a coordinate where the row indices
differ. Thus $HH^\top=2^t I$. The sum of the entries of $H$ in a
rectangle $R$ has absolute value at most $2^{t/2}\sqrt{|R|}$ by the
operator norm bound. The fixed protocol partitions $2^{2t}$ inputs into
at most $2^{d_{\rm bit}}$ leaf rectangles, with a constant prediction
on each. Applying Cauchy--Schwarz to their square roots and dividing
by $2^{2t}$ bounds correlation by $2^{(d_{\rm bit}-t)/2}$. Correctness
gives correlation at least $1-2\varepsilon$.
\end{proof}

\begin{proposition}[Exact additive replies]\label{p:add}
Suppose each query specifies an abelian group and functions $g_r$,
with only the exact sum $F(S)=\sum_r g_r(s_r)$ returned. These choices
may be adaptive. Suppose the answer alphabet on the inputs compatible
with the visible history has size at most $2^{b_j}$ at query $j$, with
$b_j$ a public nonnegative integer at that history. For any observer deciding feasibility with
worst-case error $\varepsilon<1/2$, we have
\[
 2\max_{\rm executions}\sum_j b_j\ \ge\ t+2\clog(1-2\varepsilon).
\]
If each query allows $\Theta(\log n)$ bits of exact answer, the optimal
number for constant error below $1/2$ is $\Theta(n/\log n)$.
\end{proposition}

\begin{proof}
Use the observer's coins as public randomness. At a communication
prefix the parties maintain the same visible query history. Its
internal simulation rectangle may be smaller than the set consistent
with the visible answers. For the next query,
$F(S(x,y))=A(x)+C(y)$ by Lemma~\ref{l:ip}. Choose the first
$(x_0,y_0)$ of the current nonempty rectangle in a public order.
The parties send indices of $F(S(x,y_0))$ and $F(S(x_0,y))$ in the
common answer alphabet. Both cross inputs belong to the rectangle.
Subtract $F(S(x_0,y_0))$ from the sum of the two replies. This recovers
$F(S(x,y))$ at a cost of at most $2b_j$ bits, even if the partial
sums separately have very large ranges. Each message restricts one side
only. Passing the reconstructed answer to the observer is a deterministic
function of this transcript and makes no further restriction.
Enumeration of the finite tables here is only for the communication
bound. Apply Lemma~\ref{l:comm}. Conversely pack a batch of bits from
Lemma~\ref{l:ip} using successive powers of two as weights, assigning
the nonzero contribution to the active rank. Batches of order $\log n$
suffice.
\end{proof}

For a fixed nonadaptive list of such sums, fewer than $t$ answer bits
in total force an exact collision with opposite labels. Fix $y=0$ to
obtain two colliding $x$ strings. Changing $y$ to a unit vector on a
coordinate at which they differ preserves every collision by additivity
and reverses one label.

Proposition~\ref{p:add} includes finite groups and exact sums with
finite answer alphabets. Reporting just the sign of an unreported sum
requires a separate argument. Rounding a real sum at each query can destroy
the identity used in the proof. On bits, $\operatorname{round}(0.4x+0.4y)$
vanishes at $(0,0),(1,0),(0,1)$ and equals one at $(1,1)$.
A bound on the number of rounded answers alone therefore does not
justify this simulation. The matrix argument in Section~\ref{s:model}
uses a common admissible reply for each tuple of exact segment sums.

\section{Transport along the prescribed paths}\label{s:remote}

\subsection{The equation and the frame}
Use the paired divisor kernel and the system of
\cite[(1.1), (5.2)]{H6}, taking $D_*=8$, period
$\operatorname{lcm}(1,\ldots,8)=840$ and shift $12$.
The survey~\cite[(6.1)]{H39} exhibits the shift-one member of the
same family. Define $\beta(j)=\tau(|j|)-2$ for $|j|\ge2$ and
$\beta(j)=0$ otherwise, where $\tau$ counts positive divisors. Put
\[
 A(z)=\frac{\pi}{840}\cot\frac{\pi(z-1)}{840},\qquad
 \cB(z)=\sum_{j\ge2}\beta(j)
       \left(\frac1{z-j}+\frac1{z+j}\right),\qquad
 \cB_\pm(z)=\cB(z\pm12).
\]
The series converges normally away from its poles by pairing and
$\beta(j)\le2\sqrt j$ for $j\ge2$. We solve the column system
\begin{equation}\label{eq:ode}
 2\pi\ii Y'=\begin{pmatrix}
 0&A&0\\0&-\cB_-&\cB\\0&0&-\cB_--\cB_+
 \end{pmatrix}Y
\end{equation}
on $\mathbb C\setminus\Z$, retaining a mark even at a removable point.
The input selects paths. The differential equation stays fixed.

At base point $-\ii/4$ start with the identity. The letter $L_m$
runs horizontally to $m-\ii/4$, makes one counterclockwise turn on
the circle of radius $1/4$ about $m$, then retraces the access.
Its inverse follows the reversed path. For chronological concatenation
$UV$ the terminal matrix satisfies $T(UV)=T(V)T(U)$.
All matrices are expressed in the original frame unless a conjugation
is specified. Use the maximum absolute row-sum norm $\norm{\cdot}$.

For a word $V$ of remote letters $L_{s_a}^{\pm1}$, let $w_a$ be
its signed number of turns at rank $a$, positive for counterclockwise.
Put
\begin{equation}\label{eq:diag}
 A_\pm(V)=\sum_a w_a\beta(s_a\pm12),\qquad
 D(V)=\diag(1,\ee^{-A_-(V)},\ee^{-A_-(V)-A_+(V)}).
\end{equation}
These are the exact diagonal entries, by integration of the scalar
diagonal equations. Control of the corresponding off-diagonal entries
requires the choice of access.

\begin{theorem}\label{t:remote}
There is one unit upper triangular matrix $N$, independent of the
input, with $\norm{N^{\pm1}}\le10^{34}$, such that for $n\ge9$,
\begin{align}
 \norm{NT(L_m^{\pm1})N^{-1}-D(L_m^{\pm1})}
    &\le K^{-0.23K}\qquad(K<m<2K,\ m\in\Z),\label{eq:singleerr}\\
 \norm{T(V)-N^{-1}D(V)N}&\le K^{-K/5}
        \qquad (|V|\le n^3).\label{eq:worderr}
\end{align}
In the first line the single-letter diagonal uses the indicated
center. The second line holds for arbitrary interleaving and inverses.
\end{theorem}

\begin{proof}
\emph{Loss on the horizontal access.}
Factor the fundamental matrix at $x-\ii/4$ into
$C(x)=\diag(1,u(x),u(x)v(x))N(x)$, with unit initial values
and a unit upper triangular factor. The scalar logarithmic
derivatives are $-\cB_-/(2\pi\ii)$ and $-\cB_+/(2\pi\ii)$.
In the lower half-plane every summand of the imaginary part is
nonnegative. Thus $|u|,|v|\le1$ and
\[
 -\log |u(x)|=\frac1{2\pi}\int_0^x
     \Im\cB(t-12-\ii/4)\,\dd t ,
\]
with $+12$ in place of $-12$ for $v$. Here $\log$ denotes the natural
logarithm. For $X\ge1$ count ordered products with both factors at
least two to obtain
\[
 F(X)=\sum_{2\le j\le X}\beta(j)
     =\sum_{d\le X}\lfloor X/d\rfloor-2\lfloor X\rfloor+1,
 \qquad X\log X-3X\le F(X)\le X(1+\log X).
\]
The inequalities follow by summing $X/d-1\le\lfloor X/d\rfloor
\le X/d$ and bounding the harmonic sum by integrals.
For $x\ge10^8$ retain only $x/8<j\le7x/8$. The shifted poles
are at least $x/10$ from either endpoint. Each unit residue
contributes at least $\arctan(4x/10)/\pi>0.49$ by integration
of the Poisson kernel. The retained weight is at least
$(3/4)x\log x-3x$ by the bounds on $F$. Hence
\begin{equation}\label{eq:loss}
 |u(x)|,\ |v(x)|\le\exp(-x\log x/4)\qquad(x\ge10^8).
\end{equation}

\emph{Uniform coefficient bounds.}
Put $T_0=x+16$ and $g(x)=10^3\sqrt{T_0}\log T_0$.
The coefficient in \eqref{eq:ode}, including division by $2\pi\ii$,
has norm at most $g(x)$ at $x-\ii/4$ and on the indicated circle
when $x$ is an integer. Indeed every kernel argument $w$ has
$|w|\le T_0$ and distance at least $1/4$ from the integers.
For $j\le2T_0$ each weight is at most $3\sqrt{T_0}$.
Group the signed poles in unit intervals of distance from $\Re w$.
There are at most two poles at each such distance range, and the
sum of reciprocal distances is bounded by $12+2\log(4T_0+1)$.
The paired tail is bounded by
$6T_0\sum_{j>2T_0}j^{-3/2}\le12\sqrt{T_0}$.
For $A$ use $|\sin(a+\ii b)|^2=\sin^2 a+\sinh^2 b$ and the distance
from $1+840\Z$ to get $|A|\le10$. These estimates imply the stated
row-sum bound with room to spare.

\emph{A common limiting matrix.}
Substitution yields
\[
 N'(x)=G(x)N(x),\qquad
 2\pi\ii G=A u E_{12}+\cB v E_{23},
\]
where $E_{ij}$ are the matrix units and the coefficients are evaluated
on the access. We have $\norm G\le g(x)$ throughout, and by
\eqref{eq:loss} the bound is at most $\exp(-0.24x\log x)$ for
$x\ge10^8$. Thus $I_G=\int_0^\infty\norm G\,\dd x<2\cdot10^{16}$,
using $10^8g(10^8)$ on the first interval. All products of three
strictly upper triangular matrices of this size vanish. Both ordered
integral expansions, for $N(x)$ and for $N(x)^{-1}$, terminate after
the quadratic term. Each norm is bounded by
$1+I_G+I_G^2<10^{34}$. Integrate the derivatives of the two matrices
from $x$ to infinity. Since the derivative of $0.24x\log x$ exceeds
one there, the limits are inverse to one another and
\begin{equation}\label{eq:tail}
 \norm{N(x)^{\pm1}-N^{\pm1}}
 \le 10^{34}\exp(-0.24x\log x)\qquad(x\ge10^8).
\end{equation}

\emph{Circle and return.}
Let $H_m$ be the transport around the actual circle from its bottom
point. Its length is $\pi/2$, so $\norm{H_m^{\pm1}}\le\exp(2g(m))$.
The based matrix is $C(m)^{-1}H_m^{\pm1}C(m)$. Conjugating the
circle by the diagonal of $C(m)$ multiplies entries $12,13,23$ by
$u,uv,v$, respectively. With $D_m$ the corresponding exact diagonal
and $U_m=NN(m)^{-1}$ we obtain
\[
 NT(L_m^{\pm1})N^{-1}=U_m(D_m+E_m)U_m^{-1},
\]
\[
 \norm{U_m^{\pm1}-I}\le10^{68}\ee^{-0.24m\log m},\qquad
 \norm{E_m}\le\ee^{2g(m)-m\log m/4}.
\]
The first bound uses \eqref{eq:tail}, the second \eqref{eq:loss}.
From $P>c_L\ge9L^9$ and $K>P^6$ we have $K>10^{80}$ and
$n^3\le K^{1/12}$. In particular $2g(m)\le0.01m\log m$ and
$\norm{D_m}\le\exp(8\sqrt K)$ by the divisor bound. Since
$\norm{U_m^{\pm1}}\le2$, the total error is at most
\[
 3\cdot10^{68}\ee^{-0.24K\log K+8\sqrt K}
       +4\ee^{-0.24K\log K}\le K^{-0.23K}.
\]
This proves \eqref{eq:singleerr}. Finally telescope the replacements in the word
and return to the original frame. The bound is
\[
 10^{68}|V|K^{-0.23K}\exp((8\sqrt K+1)|V|)\le K^{-K/5},
\]
since $|V|\le K^{1/12}$. Only the diagonal replacements commute.
\end{proof}

\section{Queries with reference loops}\label{s:model}

\subsection{What the observer can choose and see}
The hidden input is $S(x,y)$ of Lemma~\ref{l:ip}. The observer knows
$n$ and all public specifications of the family. A query supplies a
rule for executing a chronological word
\begin{equation}\label{eq:word}
 V_0 H_1 V_1\cdots H_h V_h .
\end{equation}
The $V_j$ are remote words and may be empty. Each $H_i$ is from
a fixed public finite alphabet of based loops at fixed small centers,
including $J=L_1$. We count each traversal separately, with inverse
traversals also costing one. Let $r=\sum_j|V_j|$. For every input
$r+h\le n^3$ and $h\le\kappa$. The reference list, its length $h$,
the decision rules and the requested precision $p$ are chosen from
the visible history and the observer's coins before the query.
There are no intermediate observations.

The reply is one $3$-by-$3$ matrix in the original frame. Each complex
entry is within $2^{-p}$ in modulus of the exact entry, where
\begin{equation}\label{eq:p}
 2\le p\le K\clog K/6,\qquad p\in\Z .
\end{equation}
One may use dyadic real and imaginary parts on a mesh $2^{-p-4}$
with unrestricted integer parts. The proofs also work with arbitrary
replies satisfying the error bound. The observer learns no raw
scalar, wiring, execution path, actual length, control decision,
intermediate matrix or execution time. The observer may adapt to past
matrices and must succeed with probability at least $2/3$ on every
input against every admissible strategy for choosing the errors.
The cost is the largest number of queries over inputs, errors and coins.
The observation model charges generation and readout separately in
Section~\ref{s:cost}. It imposes no time bound on the observer's
postprocessing for the lower bound.

\subsection{Two locality rules}
For a fixed public history, write $w_{j,a}$ for the signed winding
at rank $a$ in $V_j$.

\begin{definition}[Segment rule]\label{d:local}
For every $j,a$ the value $w_{j,a}$ is determined by the rank
and its scalar $s_a$, with the query specification held fixed.
Interleaving within a segment is arbitrary. The bound applies even
when the order within a segment depends on the input.
\end{definition}

\begin{definition}[Single-rank controls]\label{d:ctl}
The query may use a public binary tree of depth at most $\gamma$.
Each internal node specifies a rank and a function of its single scalar
with one output bit. The outcome selects a child. Thus the next rank
and termination depend only on the earlier decisions and public data.
At every leaf the segment rule must hold on all inputs that reach it.
In addition the total winding of each rank over the whole word must
be a function of that rank and its scalar alone, independent of the
control decisions at other ranks.
\end{definition}

For example, one decision may swap two equal-length instruction blocks
on opposite sides of a reference. The lower bound allows all schedules
in Definition~\ref{d:ctl}. Every upper bound below can further preserve
the complete ordered signed stream of each rank as a single-rank
function. Formally, deleting all other letters from the word must then
give the same signed sequence for a fixed $a,s_a$ at that history.
This stronger stream condition alone does not imply the segment rule.
All decisions are internal to the execution. An unrestricted function
of several ranks may not be charged as a single control bit.

\begin{theorem}[Query tradeoff]\label{t:query}
For sufficiently large $n=3(t+2)$, write $Q(n,\kappa,\gamma)$ for
the minimum worst-case cost under Definition~\ref{d:ctl}.
With zero controls the segment rule applies. Uniformly in the budgets,
\begin{align}
 Q(n,0,\gamma)&=\Theta(n/\log n),\label{eq:pure}\\
 Q(n,\kappa,\gamma)
   &=\Theta\left(\max\left\{1,\frac{n}{\gamma+(\kappa+1)\log n}\right\}\right)
                       \qquad(\kappa\ge1).\label{eq:rate}
\end{align}
The same orders hold under the stronger stream condition.
Precision \mbox{$p=2$} suffices. With one reference a single query needs at least $t-O(\log n)$
binary decisions on some execution, and $t$ suffice. With no controls,
constant query complexity requires $\Omega(n/\log n)$ references in
total in the worst case, and that many suffice.
\end{theorem}

\subsection{The ordered product with references}
Let
\[
 B_*=\max\big(1,\max_H\norm{NT(H)N^{-1}}\big),\qquad
 \Delta_*=\max_{S,a,\pm}\beta(s_a\pm12).
\]
The first maximum uses the fixed reference alphabet, the second the
entire promise family for $n$. We have $\Delta_*\le4\lceil\sqrt K\rceil$
and $\Delta_*=n^{o(1)}$. In fact for any fixed $\delta>0$ and all
large primes $p_0$, $e+1\le2^e\le p_0^{\delta e}$. For each smaller
prime the ratio $(e+1)/p_0^{\delta e}$ has a finite supremum.
Multiplying gives $\tau(m)=O_\delta(m^\delta)$ and the claim follows
from $m=O(n^{73})$ here.

Set $\widehat H_i=NT(H_i)N^{-1}$ and form the ordered product
\[
 Z_0=D(V_0),\qquad Z_i=D(V_i)\widehat H_i Z_{i-1}
       \quad(1\le i\le h).
\]
Use $N^{-1}Z_hN$ in the original frame. Each segment requires only
the two integers in \eqref{eq:diag}. Telescoping only the remote
letters, using \eqref{eq:singleerr} and bounding both the exact and
replacement remote norms by $\exp(8\sqrt K+1)$ in the common frame,
gives the full error bound
\begin{equation}\label{eq:rho}
 \rho(r,h)=10^{68}r K^{-0.23K}\exp((8\sqrt K+1)r) B_*^h .
\end{equation}
The simulation below works whenever $\rho(r,h)\le 2^{-p-2}$ on all
permitted executions. This holds under \eqref{eq:p} for all sufficiently
large $n$. Indeed $r+h\le n^3\le K^{1/12}$ and
$K^{1/12}(\sqrt K+\log B_*)=o(K\log K)$. Rounding the approximant
by one fixed convention to the mesh above costs less than $2^{-p-2}$
per entry. Consequently a single legal reply strategy depends only
on the reference list and the segment sums, even when two actual
lengths differ.

\subsection{Simulating controls and proving the lower bound}
For $r$ remote letters and $h$ references define
\begin{equation}\label{eq:charge}
 C(r,h)=8(h+1)\left[1+\clog\left(1+\frac{\Delta_*r}{2(h+1)}\right)\right].
\end{equation}
If query $j$ uses $g_j$ actual binary decisions, then for any worst-case
error $\varepsilon<1/2$,
\begin{equation}\label{eq:jointcost}
 \boxed{\displaystyle
 \max_{\rm executions}\sum_j\big(g_j+C(r_j,h_j)\big)
       \ \ge\ t+2\clog(1-2\varepsilon).}
\end{equation}

\begin{proof}
Use the fixed admissible reply strategy just defined. Both parties
simulate the observer with the same coins. Inductively each internal
communication prefix determines a rectangle $X\times Y$ and a single
visible history. At the root of a query the reference list and the
control tree are common knowledge. At a node naming a rank that
depends on $x$, Alice sends its bit. For a $y$ rank Bob sends the
bit. Constant ranks may be assigned to Alice. In the first case the
new set has the form $X'\times Y$, in the second $X\times Y'$.
The next node is public from the transcript, including whether this
node is a leaf. In particular a fixed decision path imposes no uncharged
joint predicate on the two inputs.

At a leaf of the control tree, fix the coins and the communication
prefix. For each rank
and each value it attains on the surviving rectangle, choose any input
in the rectangle witnessing that value. Its segment windings at that
rank define a common table, independent of the witness by
Definition~\ref{d:ctl}. The communication bound allows unlimited time
to form the table. Each party forms the two contributions
of its ranks to each segment. The resulting \mbox{$4(h+1)$} signed integers
have total absolute value at most $2\Delta_* r$, since a remote
letter contributes to two weights, and cancellations only reduce this
bound. Send them in fixed order. Encode $z$ by a sign bit and the
Elias gamma code of $|z|+1$ (write the binary expansion preceded by
one fewer zeros than its length). The length is at most
$2+2\clog(1+|z|)$. Jensen's inequality gives \eqref{eq:charge}.
The codes are prefix-free and the number of fields is public. There
is no transmission of $r$. At each bit, including bits inside a
variable-length field, the sender is known and only the sender's side
of the rectangle is restricted.

Both parties now know the sums and the common rounded matrix. No leaf
is subdivided when the observer receives this deterministic function
of their messages. The parties retain the finer internal transcript.
This proves the induction for adaptive queries. For each fixed set
of coins the rounded table may be fixed in advance on the finite
set of possible sums. The argument places no computational assumption
on the synthesis of these matrices. Lemma~\ref{l:comm} gives
\eqref{eq:jointcost}.
\end{proof}

At $\varepsilon=1/3$ the right side is $t-2\clog 3$.
As $C(r,h)=O((h+1)\log n)$, the lower bound in
\eqref{eq:rate} follows, including the trivial lower bound one
because both labels occur. With one query and one reference,
$g_1\ge t-2\clog3-C(n^3,1)$ on some execution. When $h=0$ the
whole-word condition permits the parties to compute the two sums
directly, without simulating any controls. This proves the lower
bound in \eqref{eq:pure}.

\section{One reference and the matching algorithms}\label{s:marker}

\subsection{An exact identity at the first mark}
The upper bounds use only $J=L_1$. Its access contributes a
constant that must be retained in the decoder.

\begin{lemma}\label{l:marker}
There are constants $c,d_0\in\mathbb C$ such that
\[
 T(J)=I+cE_{12}+d_0E_{13},\qquad
 c=\exp\left(-\frac1{2\pi\ii}
          \int_{-12-\ii/4}^{-11}\cB(z)\,\dd z\right),\qquad
 0.3102<|c|<0.3104 .
\]
The integral goes horizontally and then vertically up to its endpoint.
For $M_V=T(V)$ the chronological word $VJV^{-1}$ satisfies
\begin{equation}\label{eq:conj}
 M_V^{-1}T(J)M_V
 =I+c(M_V)_{22}E_{12}+
       \big(c(M_V)_{23}+d_0(M_V)_{33}\big)E_{13}.
\end{equation}
\end{lemma}
\begin{proof}
The three weights $\beta(-11),\beta(1),\beta(13)$ vanish. The bottom
two rows of the solution are holomorphic through the disk about $1$.
Their continuation returns to its initial value after the full path.
The access and return contributions to the top row cancel. Since $A$
has residue one, its circular integral against the second row divided
by $2\pi\ii$ gives the second row evaluated at the center, after
transport along the access. This gives the displayed formula for $c$
by translation in the equation for entry $22$, and defines $d_0$ by
entry $23$ of the continued solution at the center. The first column
of every transport matrix is the first basis vector, which proves
\eqref{eq:conj} by multiplication.

Here are details for a reproducible bound on the modulus. Write
$a=-12-\ii/4,\ b_0=-11$, and $F=\int_a^{b_0}\cB(z)\,\dd z$.
Use the paired primitive $\log(j^2-z^2)$ with the argument continued
in the lower half-plane along this path. Terms of zero weight are
omitted. Since $a^2=2303/16+6\ii$, put
$\theta_j=\arctan(96/|16j^2-2303|)$. At the negative real axis
the limiting argument is $-\pi$. It follows that
\[
 \Im F=-\sum_{j=2}^{10}\beta(j)\theta_j+
 4\big(\pi/2-\arctan(1/96)\big)+\sum_{j\ge13}\beta(j)\theta_j,
 \qquad |c|=\ee^{-\Im F/(2\pi)}.
\]
For $j>N_0=128$, put $x=6/(j^2-2303/16)$.
Using $x-x^3/3\le\arctan x\le x$ gives
\[
 \frac{6}{j^2}\le\theta_j\le
 \frac{6}{j^2}\left(1-\frac{144}{(N_0+1)^2}\right)^{-1}.
\]
For the lower bound one uses $x^2/3\le2303/(16j^2)$.
The tail weight is
$(\pi^2/6-1)^2-\sum_{j=2}^{N_0}\beta(j)/j^2$ by counting ordered
factor pairs. In the finite part and in
$\pi=16\arctan(1/5)-4\arctan(1/239)$ use the first 16 and 17
terms of the alternating arctangent series as brackets. These give
$1.17018<\Im F/(2\pi)<1.17052$. The degree 19 and 20 Taylor
polynomials for $\exp(-x)$ at these endpoints give the claimed
bounds. The rational operations are reproduced in
\texttt{verify\_marker.py}.
\end{proof}

All products of two matrices in the span of $E_{12},E_{13}$ vanish.
Consequently a product of conjugates in \eqref{eq:conj} adds their
two off-diagonal entries separately. In particular each prefix $V$
contributes exactly $c\exp(-A_-(V))$ to entry $12$.

\subsection{One reference at a prescribed ordinal}\label{s:one}
For each internal triple let $m_i(u)$ be its even selector at $b_i$
for $x_i=u$. These two hypothetical values are public, regardless
of the actual wiring. Compute
\[
 \lambda_i=\beta(m_i(1)-12)=2^{e_i}u_i,\qquad
 u_i\text{ odd},\qquad E=\max_i e_i,\qquad w_i=2^{E-e_i}.
\]
The weights are positive since each argument is even and greater
than two. Choose a fixed even token item $m_*$, possible by the
alternation of token parities. Denote the active remote letter by
$P_i=L_{m_i(x_i)}$. Each of the two selector ranks acts only if
its own scalar is even. Define two blocks of length $2w_i$ by
\[
 F_i=\begin{cases}
 P_i^{-w_i}P_i^{w_i},&x_i=0,\\
 P_i^{-2w_i},&x_i=1,
 \end{cases}
 \qquad
 D_i=(L_{m_*}L_{m_*}^{-1})^{w_i}.
\]
The selector releases the ordered stream $F_i F_i^{-1}$. The binary
decision at the prescribed even selector of $a_i$ reads the predecessor
comparison of Lemma~\ref{l:ip}. This bit exchanges the two equal-length
blocks $F_i^{-1}$ and $D_i$ without reading their contents.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Control & Block before $J$ & Block after $J$\\
\midrule
$y_i=0$ & $F_iF_i^{-1}$ & $D_i$\\
$y_i=1$ & $F_iD_i$ & $F_i^{-1}$\\
\bottomrule
\end{tabular}
\end{center}
Concatenate the left blocks in increasing index order, traverse
$J$ once, then concatenate the right blocks in decreasing index order.
The length is $6\sum_i w_i+1$, and $J$ occupies position
$4\sum_i w_i+1$, counting from one. The projection to $m_*$ consists
of identical cancelling pairs regardless of their placement. All
remote windings vanish in the whole word, and removing $J$ gives a
word that freely reduces to the identity.

After cancellation on each side, the resulting word is $VJV^{-1}$,
where $V$ contains just the surviving $F_i$ in increasing order. Its
exponent in entry $12$ is determined by
\begin{equation}\label{eq:controlled}
 S=-A_-(V)=2\sum_i w_i\lambda_i x_i y_i
     =2^{E+1}\sum_i u_i x_i y_i .
\end{equation}
The products of bits in \eqref{eq:controlled} describe the effect of
the schedule. No decision evaluates such a product. Each tests just
one rank. The actual input includes no membership table, correct
partition or feasibility advice.

Let $z$ be the received entry $12$. With absolute error at most $1/4$,
$|z|<1$ exactly when $S=0$. Otherwise $S\ge2$ and
\[
 |\log(|z|/0.31)-S|
 \le-\log\big(1-0.25/(0.31\ee^2)\big)+\log(0.311/0.31)<0.13 .
\]
Round to the nearest integer and take the parity of $S/2^{E+1}$.
This gives $\IP(x,y)$. Both the exponent and the word length are
at most $n^{1+o(1)}$ since $w_i\le\max_j\lambda_j\le\Delta_*$.
For $\gamma\ge1$ apply the construction to at most $\gamma$
coordinates per query and XOR the resulting parities. This takes
at most $\lceil t/\gamma\rceil$ queries with one reference each.

\subsection{Packing batches without any controls}\label{s:pack}
Let $\ell=\lfloor(\clog n)/4\rfloor$ and choose the public integer
$D_{\rm w}=\lceil n^{1/8}\rceil\ge\Delta_*$ for sufficiently large $n$.
Put $W=(\ell+1)D_{\rm w}$.
Split the $2t$ bits of $x,y$ in a public order into batches of
$\ell$ bits, padding with zeros. Use $h$ batches in a query,
where $1\le h\le\kappa$ and $h$ is at most the number remaining.

In a remote word $V_j$ use eight inverse visits to $m_*$ first.
At position $i$ within the batch, $0\le i<\ell$, an active bit
equal to one gives $\lceil W2^i/\lambda\rceil$ inverse letters at
its even scalar $m$, where $\lambda=\beta(m-12)$. A zero gives no
letter there. This uses only the active rank's own scalar. For batch
value $z_j$ let $T_j=-A_-(V_j)$. Rounding each multiplicity up adds
less than the corresponding weight, whence
\begin{equation}\label{eq:batch}
 T_j=G+Wz_j+\eta_j,\qquad G=8\beta(m_*-12)\ge8,\qquad
 0\le\eta_j\le\ell D_{\rm w}<W .
\end{equation}
Use the chronological path
\begin{equation}\label{eq:prefix}
 V_1 J V_2 J\cdots V_h J (V_1V_2\cdots V_h)^{-1}.
\end{equation}
The last segment is the inverse of the remote subsequence alone.
It respects the segment rule and the signed stream condition.
Put $U_j=V_1\cdots V_j$. Cancelling $U_j^{-1}U_{j+1}=V_{j+1}$
in the concatenation of $U_j J U_j^{-1}$ recovers \eqref{eq:prefix}.
By Lemma~\ref{l:marker} its exact entry $12$ is
\[
 c\sum_{j=1}^h\ee^{S_j},\qquad S_j=\sum_{i=1}^j T_i .
\]
The exponents are integers with successive gaps at least eight,
including the gap from zero. We have
\begin{equation}\label{eq:budget}
 S_h\le\Lambda=h(G+W2^\ell),\qquad
 r+h\le2h(8+\ell+W2^\ell)+h\le n^3
\end{equation}
for large $n$, since $h\le\lceil 2t/\ell\rceil$.

Divide the modulus of the received entry by a high precision
approximation of $|c|$. The observation error after exact normalization
is less than $0.81$. Allow a further absolute error of less than one
for normalization and all the subtractions combined. At every step
the relative perturbation of the largest remaining exponential is
bounded by
\[
 \frac{\ee^{-8}}{1-\ee^{-8}}+2\ee^{-8}<0.002 .
\]
Round the logarithm to get its exponent exactly, subtract the rebuilt
exponential and continue in decreasing order. Taking differences
recovers all $T_j$, whence $z_j=\lfloor(T_j-G)/W\rfloor$.
Section~\ref{s:cost} gives the working precision for this subtraction.

Taking as many batches as possible per query costs
$\lceil 2t/(\kappa\ell)\rceil$ queries. With no reference take one
inverse batch per query and read $\ee^{T_j}$ directly in entry $22$.
Rounding the logarithm of the real part succeeds since
$-\log(3/4)<1/2$. For $\kappa\ge1$ choose the cheaper of the batch
and controlled algorithms when both are available. The sum of two
nonnegative quantities is within a factor two of their maximum.
Together with \eqref{eq:jointcost} this proves Theorem~\ref{t:query}.

The segment-only rate also holds under a reduced letter allowance
of at least $(\kappa+1)n^\delta$ within the original cap, for any
fixed $\delta>0$. Use $\ell=\lfloor\min(\delta/2,1/4)\clog n\rfloor$
and the public bound $\max(1,\Delta_*)$ for the stride calculation.
The factor $8+\ell+W2^\ell$ is then $o(n^\delta)$.
For shorter budgets \eqref{eq:jointcost} still gives the actual-cost
lower bound.

\section{Precision, costs and limits of the model}\label{s:cost}

\subsection{A positive-prefix subclass}
We first consider how the available precision enters a case where
the signal decays. Impose the segment rule with no controls and the
form \eqref{eq:prefix}, with each $V_j$ now a word of positive turns.
The final segment still retraces the remote subsequence. Thus inverse
turns are used in the return.

\begin{proposition}\label{p:damped}
Write $C_0=1+|c|+2|cN_{23}|+|d_0|$. At a query with $h\ge1$
references and precision $p$, put
\[
 T_*=\left\lceil (p+3)\log 2+\log(hC_0)\right\rceil,\qquad
 C_{\rm pos}(h,p)=4\left\lceil\clog\binom{T_*+h}{h}\right\rceil .
\]
In \eqref{eq:jointcost} one may replace $C(r,h)$ by
$\min(C(r,h),C_{\rm pos}(h,p))$ when the cheaper scheme is known
from the public query. Without any public length information,
$C_{\rm pos}(h,p)$ alone is always valid. One may also use the
minimum with two extra bits per query. For $h=0$ the charge is zero.
At constant $p$ this subclass requires $\Omega(n/\log^2 n)$ queries.
One query requires $p=\Omega(n/\log n)$, improved to $p=\Omega(n)$
if $h=O(n)$. Conversely there is a one-query construction with
$h=2t$, $p=n^{1+o(1)}$ and uniformly bounded terminal entries.
\end{proposition}
\begin{proof}
For the remote prefix $U_j$ put $P_j=T(U_j)$. Write $A_j=A_-(U_j)$, $C_j=A_+(U_j)$.
Equation~\eqref{eq:conj} gives only two entries in addition to the
identity. They are
\[
 c\sum_j\ee^{-A_j},\qquad
 c\sum_j(P_j)_{23}+d_0\sum_j\ee^{-A_j-C_j}.
\]
In particular the second expression contains a cross term. By
\eqref{eq:worderr} and the $23$ entry of $N^{-1}D(U_j)N$,
\[
 \left|(P_j)_{23}-N_{23}
      \big(\ee^{-A_j}-\ee^{-A_j-C_j}\big)\right|\le K^{-K/5}.
\]
The nonnegative sequences $A_j$ and $A_j+C_j$ are nondecreasing,
as are the contributions of either party. Cap every contribution at
$T_*$. For nonnegative $a,b$, capping $\min(a,T_*)+\min(b,T_*)$ again
gives $\min(a+b,T_*)$. Replacing the joint sequences by these capped
ones therefore gives a model error in each entry at most
\[
 hC_0\ee^{-T_*}+h|c|K^{-K/5}\le2^{-p-2}
\]
for sufficiently large $n$ by \eqref{eq:p}. There is room for a
common dyadic rounding. Each of the four nondecreasing integer
sequences has $\binom{T_*+h}{h}$ possibilities by counting multiplicities.
Its index suffices. Use this admissible reply strategy throughout the
protocol. If one uses the ordinary segment messages on a publicly
specified query, they too determine both capped sequences and hence
the same answer. For a hidden length, each party may independently
choose the shorter of its two encodings, preceding it by one format
bit. From ordinary contributions it is possible to form that party's
capped cumulative sequences. The sum of the two shorter lengths is
at most the smaller of the two total lengths, giving the additional
two-bit version.

At constant $p$ we have $T_*=O(1+\log n)$, and
$\binom{T_*+h}{h}\le(h+1)^{T_*}$ by encoding the number of entries below
each threshold. Lemma~\ref{l:comm} gives the query lower bound.
With one query the same inequality requires
$(p+O(1+\log n))\log(n+1)=\Omega(n)$.
If $h=O(n)$ and $p=o(n)$, then $T_*=o(n)$ and
\[
 \log\binom{T_*+h}{T_*}\le T_*\log\big(\ee(1+h/T_*)\big)=o(n).
\]
The argument also excludes any subsequence with $p/n\to0$.

For the upper bound take the batches of Section~\ref{s:pack} in the
positive direction and then retrace. The terms are now $\ee^{-S_j}$
with $S_j$ as in \eqref{eq:budget}. Taking
$p\ge\lceil\Lambda/\log 2\rceil+5$ bounds the normalized observation
error by $\ee^{-\Lambda}/(32|c|)$. Reserve enough arithmetic precision
to keep all errors combined below $\ee^{-\Lambda}/4$.
Start with the largest term $\ee^{-S_1}$. At each step the relative
perturbation is less than $1/4+\ee^{-8}/(1-\ee^{-8})<0.251$.
The negative logarithm rounds to the desired integer.
Now $A_j\ge 8j$, so the sums of the diagonal terms are bounded by
geometric series, and the accumulated $23$ approximation error is
at most $hK^{-K/5}$. Every terminal entry remains bounded.
Take $\ell=1$, $D_{\rm w}=\max(1,\Delta_*)$ and $h=2t$ in the
construction. Then $\Lambda=n^{1+o(1)}$, and the stated precision
and length bounds follow.
\end{proof}

The proposition concerns positive prefixes and a final retracing.
It leaves open the corresponding precision tradeoff for arbitrary
words with bounded terminal entries.

\subsection{Two useful changes of hypothesis}
\emph{A mandatory positive tour.}
Suppose there is no reference and every rank must be visited at least
once, with only positive turns. For each variable the fillers include
$6n+1$ consecutive integers. At least $3n^2$ of these items are even,
and both shifted arguments at each are composite. Both sums in
\eqref{eq:diag} are at least $3n^2$. Hence for $n\ge9$,
\[
 \norm{T(V)-N^{-1}E_{11}N}
   \le K^{-K/5}+10^{68}\ee^{-3n^2}<2^{-n^2-1}.
\]
If $p\le n^2$, a single rounded matrix can answer every query on
every input. Repetition cannot give a uniform advantage against
such adversarial errors.

\emph{Public wiring.}
Return to the fixed cycles of Section~\ref{s:mom}. One pure remote
query suffices when inverse turns and omissions are allowed.
For each vertex $v$, compute the even selector $m_v$ that occurs for
incoming sign one. It cannot occur for incoming sign zero. Indeed
the two possible incoming tokens differ by a nonzero increment
smaller than the private-token increment, so even across the two
candidate ranks equality is impossible. Put
$\beta(m_v-12)=2^{e_v}u_v$ with $u_v$ odd,
$E=\max e_v$ and $Q_0=1+\sum_{v\in C_1}u_v$, where $C_1,C_2$
are the public cycles. If the selector occurs, use $2^{E-e_v}$
inverse visits on $C_1$ and $Q_0$ times that number on $C_2$.
Entry $22$ is exactly
\[
 \exp\big(2^E(S_1+Q_0S_2)\big),\qquad
 S_i=\sum_{v\in C_i:\ \text{incoming sign one}}u_v .
\]
Round the logarithm as before. Division by $2^E$ followed by quotient
and remainder modulo $Q_0$ yields both sums, hence both parities.
The length is $n^{2+o(1)}$ or smaller. This comparison uses the
cycle membership table. The single-reference algorithm of
Section~\ref{s:one} uses the variable family without that table.

\subsection{Binary arithmetic, path length and output size}
The following costs apply to the single-query construction in
Section~\ref{s:one}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Resource & Cost for \eqref{eq:controlled}\\
\midrule
Matrix replies & One, with $p=2$ (absolute error at most $1/4$)\\
Public setup & $O(n^2\sqrt K(\log K)^2)$ bit operations by trial division\\
Control & $t$ single-rank decisions\\
Loop traversals & $h=1$ reference and $r=6\sum_i w_i$ remote letters\\
Distance travelled & $\Theta(Kr+1)$\\
Integer bits & $\Omega(t)$ for entry $12$ alone on the all-ones input\\
Decoding & Magnitude, at most one logarithm, rounding and bit extraction\\
\bottomrule
\end{tabular}
\end{center}
Here $\kappa$ bounds references per query. The cumulative reference
cost is $\sum_j h_j$ over the executed queries.

\emph{Generating the rule.}
A reference alphabet is fixed independently of $n$. The public
candidate selectors in \eqref{eq:single} have $O(n^2)$ possible
rank-value pairs, obtained by varying the predecessor, sign and
option. Fillers, anchors and tokens add $O(n^2)$ further candidates.
This list covers every possible rank. If a maximum over all inputs
would be inconvenient, a maximum over this larger public list gives
the same subpolynomial bound and may be used wherever an upper
estimate for $\Delta_*$ is needed. Trial division for each of the two
shifted weights takes $O(\sqrt K)$ operations on $O(\log K)$-bit
integers per candidate. With schoolbook division the total is
$O(n^2\sqrt K(\log K)^2)$ bit operations. A rank can decode its
selector by a lookup in the public token list. Including a scan of
the $M$ scalars by the executor, all multiplicities and decisions
in our constructions can be generated in polynomial time in $\un$.
A tree querying $t$ control bits is implemented by the repeated
single-rank rule, without expanding its leaves.

\emph{Motion and output.}
A remote letter travels $2m+\pi/2$ units, including the return.
Total length is $\Theta(Kr+h)$ for fixed positive-length references.
In the common frame the remote norm is at most
$\exp(2\Delta_*)+K^{-0.23K}$. The norm bound for the product, with
the frame changes restored, shows that a fixed-point matrix reply
on the specified mesh can be written in
\begin{equation}\label{eq:out}
 O\big(1+p+r\Delta_*+h\log(2B_*)\big)
\end{equation}
bits for all nine complex entries. In \eqref{eq:controlled} the all-ones
input gives $S\ge2t$, so the modulus $|c|\ee^S$ accounts for the
integer-bit lower bound for fixed-point replies in the table. The decoder of
Section~\ref{s:one} uses polynomially many bit operations in the
reply length and $\log n$, given the public $E$.

\emph{Reading an exponential sum.}
For the amplified construction, $\sum_j\ee^{S_j}\le h\ee^\Lambda$.
An error of order $(h\ee^\Lambda)^{-1}$ in the normalizing constant
suffices for a small constant absolute error in the quotient, since
$|c|>0.31$. For either orientation it is enough, for instance, to
compute $|c|$ and every reconstructed exponential to absolute error
at most $\ee^{-2\Lambda}/(1000(h+1)^2)$, keeping the same tolerance
in each scalar arithmetic step. The error of division by the
approximate constant is at most $20(h\ee^\Lambda+1)$ times this
tolerance in the amplified case, and at most $20(h+1)$ times it in
the damped case. Accumulated subtraction errors add at most twice
the tolerance per recovered exponent. The modulus may be computed
by a square root with this output tolerance. A logarithm accurate
to $1/20$ suffices for every rounding decision. Thus
$O(\Lambda+\log(h+1))$ bits for each real approximation, including
integer and guard bits, suffice. The coarse bracket in
Lemma~\ref{l:marker} alone would not justify repeated subtraction.

For clarity, the normalization can be computed at that precision
without summing a polynomially decaying tail term by term. Evaluate
the paired logarithms through $j=16$ in the proof of
Lemma~\ref{l:marker}. The remaining integral is
\begin{equation}\label{eq:hptail}
 \sum_{\nu\ge1}\frac{a^{2\nu}-b_0^{2\nu}}{\nu}
 \left[(\zeta(2\nu)-1)^2-
             \sum_{j=2}^{16}\frac{\beta(j)}{j^{2\nu}}\right].
\end{equation}
Expand the two logarithms for $j\ge17$ and count ordered proper
factor pairs. The bracket equals $\sum_{j\ge17}\beta(j)j^{-2\nu}$.
It is at most $17^{-2(\nu-1)}\sum_{j\ge17}\beta(j)/j^2$.
Since $|a|^2/17^2<1/2$ the tail is geometric. To obtain $L'$ target
bits use $O(L')$ terms. Even zeta values can be evaluated by
$\zeta(2\nu)=(-1)^{\nu+1}(2\pi)^{2\nu}B_{2\nu}/(2(2\nu)!)$
with exact rational Bernoulli numbers. The usual triangular recurrence
$\sum_{j=0}^m\binom{m+1}{j}B_j=0$ for $m\ge1$, $B_0=1$, uses
polynomially many bit operations here. Indeed $(m+1)!B_m$ is integral
by induction, and the absolute numerators have polynomial bit length
by the recurrence. Allowing $O(L')$ additional real guard bits controls
the factors $|a|^{2\nu}$ and the final summation. Elementary functions
can be evaluated by range reduction and Taylor series with polynomial
bit cost in the indicated lengths. For example, reduce an argument of
$\log$ by powers of two into $[1,2]$ and use the series for
$2\operatorname{arctanh}((x-1)/(x+1))$. For $\exp$, halve the argument
to absolute value at most one and square back with guard bits for the
output size.

\emph{Input length and scope.}
On the two-cycle promise family, Lemma~\ref{l:ranks} gives binary
length $L_{\rm bin}=\Theta(n^2\log n)$ and unary length
$\un=\Theta(n^{75})$. Thus $\un=O(L_{\rm bin}^{75/2})$. The polynomial
bounds in $\un$ for generating the stated rules and decoding their
fixed-point replies are therefore polynomial in $L_{\rm bin}$ on this family.
This implication gives no such guarantee for arbitrary binary instances
or for numerical integration of \eqref{eq:ode} along arbitrary paths.

The pure remote query bound is $\Theta(\un^{1/75}/\log\un)$.
The lower bounds allow arbitrary computation after each reply and
assign no unit-time implementation to the transport. With raw input
access on the variable family one can read the selectors and compute
both parities directly. The results imply no separation of general
complexity classes.

\section{Finite checks and certificates}\label{s:checks}

The proofs above use analytic bounds and exact integer identities.
The accompanying archive makes the following separate checks
reproducible. The checks of the large integers work with their exact
binary values, without writing out the unary strings.

\subsection{Reconstruction and matched data}
The script \texttt{partitions/check\_nine.py} enumerates all
equal-sum partitions in the opening example, allowing parts of
different sizes. For $h=-2,-1,0,1$ it finds respectively $9,6,5,2$
partitions. Breadth-first search gives distance three in the two-part
move graph in the first three cases and no path in the fourth.
The public programs, data, certificates and logs are in \texttt{anc/}.
The instructions in \texttt{README.txt} include the complete
reproduction command and the two optional numerical diagnostics.

The scalar partition checker enumerated 31 small constraint systems,
including three infeasible ones, and recovered 54 partitions. A
second program checked all $340$ input pairs for $1\le t\le4$
in Lemma~\ref{l:ip}, with $185$ feasible and $155$ infeasible cases.
It checked all $740$ partitions, and for $t\le2$ used complete
token-triple enumeration as well. A check on the wiring convention
replaced the decreasing order on the second cycle by increasing order.
The local predecessor test then failed on $212$ of the $340$ inputs.

Here are two finite witnesses for the fixed cycles. For a list
$\mathcal W$ form $F(z)=\prod_{w\in\mathcal W}(1-z^w)=\sum f_i z^i$.
Use the two lists
\begin{align*}
 \mathcal W_{66}&=(2,3,4,7,8,10,11,18),\\
 \mathcal W_{373}&=(1,4,5,6,7,11,9,13,17,16,23,10,3,14,2,19,25).
\end{align*}
Expansion gives coefficients in $\{-1,0,1\}$ with $f_0=1$.
Flip the incoming edge at $3+\delta i$ on the feasible list for
$f_i=-1$ and on the infeasible list for $f_i=1$, using steps
$\delta=1,2$, respectively. Neither choice hits vertex $4$.
The two signs have equal even support sizes, $18$ and $50$ per sign
in the respective examples. The zero at one has order $8$ and $17$.
The same polynomial calculation as in Theorem~\ref{t:mom} therefore
gives the mixed moments reported below. For residues the program
compares the entire changed part of each table up through modulus $64$.
A factor with $q\mid\delta w$ already implies agreement for that $q$.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & Items & Changed ranks & $d$ & First unequal power & First unequal $H_q$\\
\midrule
66 & 26,934 & 72 & 3 & 4 & 13\\
373 & 839,256 & 200 & 6 & 7 & 15\\
\bottomrule
\end{tabular}
\end{center}
At $n=66$ the cell $(0,5)$ modulo $13$ has counts $2$ and $5$.
The archive contains both scalar lists at this size, four full
memberships, and a checker independent of their generator. For
$n=373$ it rebuilds both lists from their signed edges and checks
their hashes and partitions. In Theorem~\ref{t:construct}, the test
at $n=2^{30}$ has $l=30$, $s=3$, $Q=5$, $h_0=4$ and $d=3$.
The product has $1,296$ nonzero coefficients. Only the $2,592$
changed ranks are needed for $1,210$ cell identities, including
empty cells. The common part of this last example was not expanded.

\subsection{Reference positions and numerical controls}
At $n=9$ the one-control path has seven letters, with $J$ at position
five. All four inputs were checked directly. At $n=33$ there are
$6,936$ integers per list and nine controls. For the nine numbers
$m_i(1)-12$, we obtained the following exact prime powers in index order.
\[
 2^1,\quad 2^7,\quad 2^3,\quad 2^1,\quad 2^1,\quad
 11^1,\quad 47^1,\quad 2^1,\quad 2^1 .
\]
Each coprime cofactor lies strictly between consecutive squares,
certified by an integer square root. Its divisor count is even,
so the full divisor count is divisible by four. Hence
$\lambda_i\equiv2\pmod4$ for every $i$, and $w_i=1$.
These certificates suffice without full factorization.

The verification program extracted the two sides of Lemma~\ref{l:ip} from $512$
lists with $x=y$ and checked $12$ additional combinations directly,
including $24$ scalar partitions. Crossing the two extracted sides,
it expanded $262,144$ signed words of length $55$, with $J$ at
position $37$. Removing $J$ gave the empty reduced word in every
case. The residues of \eqref{eq:controlled} modulo eight were zero
in $131,328$ cases and four in $130,816$ cases, agreeing pointwise
with the labels. The full-stream check projects literal letters by
rank. A separate rank decoder checked all nine control budgets over
all pairs using bit-parallel operations. Constant zero controls
misclassified every infeasible input.

For small centers $1$ and $16$, a numerical check of \eqref{eq:ode}
separated the diagonal before the return. At relative solver tolerance
$10^{-12}$, the largest entrywise residual of \eqref{eq:conj} in
the recorded run was below $4\cdot10^{-13}$. Omitting the $23$ cross
term in entry $13$ gave an error of about $5.49$. Direct forward and
backward integration without diagonal extraction gave a round-trip
residual of about $8.7\cdot10^{-4}$. A distinct decoder test used
weights $10,10,6$, stride $40$, guard exponent eight, three batches
of three bits and maximum exponent $870$. Both orientations and
both endpoint perturbations were checked on all $512$ batch strings.
The large-center checks certify exponents by integer arithmetic.
No numerical integration to a 165-digit center is used.
\appendix
\section{A binary realization preserving distance}\label{s:binary}
The Lyndon coordinates and binary atom classification are due to
\cite[Lemma~2.1 and Proposition~2.2]{H80}. We include the coordinate
argument and a deletion form of the atom test to specify the verification
algorithm. Theorem~\ref{t:transfer} identifies every factorization
satisfying the length and profile conditions with an equal-size,
equal-sum partition and preserves the distance between any two of them. A binary necklace is a finite word in $a<z$ modulo
rotation, with its orientation and length retained. Write $c(W)$
for its least rotation. A cyclic shuffle of two necklaces is a
necklace whose positions can be partitioned into two subsequences
with the given cyclic orders. Define $U\odot V$ by choosing the
cyclic shuffle with least representative. The empty necklace is
the identity. An atom is a nonidentity necklace admitting no
factorization into two nonidentity necklaces.

For $d\ge1$, the order-$d$ profile of a necklace counts the
occurrences of each word of length $d$ starting at positions on
the circle, wrapping as needed. Summation over the final letters
gives every shorter profile. Let $\Fac_d(W,b)$ consist of all
unordered factorizations of $W$ into $b$ atoms whose order-$d$
profiles are equal to one another. The common profile may initially
be unspecified. The distance is $b$ minus the cardinality of the
multiset intersection. Throughout a path we require membership
in $\Fac_d(W,b)$.

\begin{theorem}\label{t:transfer}
Suppose $|S|=bu$, $u\ge1$, and $\sum_{x\in S}x=bT$ with $T$ an
integer. For any integer $s\ge2$ there is an explicit binary
necklace $W$ of length
\begin{equation}\label{eq:len}
 N=b(s+2)+2s|S|+\sum_{x\in S}x
\end{equation}
such that, simultaneously for $1\le d\le s$, $\Fac_d(W,b)$
is isometric to the equal-sum partitions of $S$ into $b$ parts of
size $u$. The sets $\Fac_d(W,b)$ all coincide. At each such $d$
the common profile is determined by $s,u,T,d$ alone.
\end{theorem}

\subsection{The coordinates of a necklace}
Use the reversed letter order $z<a$ for Lyndon comparisons, with
a proper prefix still smaller than the longer word. A Lyndon word
is strictly smaller than each nonempty proper suffix. Factor
$c(W)$ into its unique nonincreasing list of Lyndon words in the
reversed order and let $v(W)$ be their multiset. Write $L(E)$
for the nonincreasing concatenation of a multiset $E$ of Lyndon
words. Least rotations always use the original order.
\begin{lemma}\label{l:shuffle}
The map $v$ is injective and
$v(U\odot V)=v(U)+v(V)$, with multiset addition. Its image consists
precisely of $E$ for which $L(E)$ is a least rotation.
\end{lemma}
\begin{proof}
Cut a cyclic shuffle at its least rotation. Each projected word is
a rotation of its input. Replacing both projections in their fixed
positions by the least input rotations can only decrease the word.
Conversely every linear shuffle of the two least rotations is an
admissible cyclic shuffle before taking the least rotation. Hence
the minimum equals the least such linear shuffle.

At fixed length this is the greatest shuffle in the reversed order.
The leading word theorem for shuffles of Lyndon words
\cite[\S4]{MR} says that the greatest word obtainable by shuffling
the individual Lyndon factors is their nonincreasing concatenation.
A stable merge of the two lists attains it while respecting both
input orders. Unique Lyndon factorization proves the lemma.
\end{proof}

In particular the product is associative and cancellative. We
record an atom test for use also on unrestricted binary inputs.
Every nonsingleton binary Lyndon word in the reversed order starts
with $z$ and ends in $a$, as comparison with its suffixes shows.
Call it a block. A list containing blocks has ordered word
\[
 a^p L(E)z^q,
\]
where $E$ consists of the blocks alone. Write $r$ for the longest
$a$-run in these blocks. Runs do not join across block boundaries.
\begin{lemma}\label{l:atom}
For nonempty $E$, an ordered word in the image of $v$ has
$p\ge r$ and $q\ge1$. It represents an atom exactly when deleting
one singleton $a$ or one singleton $z$ both fail the least-rotation
test. If $E$ is empty the only atoms are the single letters.
\end{lemma}
\begin{proof}
With no trailing singleton $z$ the last $a$-run can be joined
to the initial run by rotation, improving the word. A longer
internal $a$-run also improves it. This gives the two inequalities.
A successful singleton deletion gives a factorization by
Lemma~\ref{l:shuffle}. Conversely a factorization involving a
factor with no blocks allows deletion of a singleton. If both
factors contain blocks then $q\ge2$ and $p\ge r+1$, since one
factor contains a longest run and the other needs an initial $a$.
Deleting a singleton $z$ leaves the initial run uniquely longest,
so the deletion succeeds. Singleton lists give the last assertion.
\end{proof}

\subsection{Proof of Theorem~\ref{t:transfer}}
Use one block $B_x=z^{s+x}a^s$ for each $x\in S$. These words
are Lyndon since a proper suffix either starts with $a$ or has
a shorter initial run of $z$'s. For a nonempty subset $I$ write
$E_I$ for its set of blocks. Put
\begin{equation}\label{eq:construct}
 c(W)=a^{b(s+1)}L(E_S)z^b,\qquad
 c(A_I)=a^{s+1}L(E_I)z .
\end{equation}
Both initial $a$-runs are uniquely longest, so the formulas are
valid also when no partition exists. They give \eqref{eq:len}.
Each $A_I$ is an atom. After deleting one initial $a$, the
rotation beginning at the last $a^s$ in the blocks starts with
$a^sza$, beating $a^szz$. Deleting the trailing $z$ also fails
by Lemma~\ref{l:atom}.

In any factorization under consideration all atoms have equal
letter counts. Each has both letters since the product does,
so it contains blocks. All blocks are distributed among the
$b$ atoms by Lemma~\ref{l:shuffle}. Every atom requires a
trailing singleton $z$, and only $b$ are available. With exactly
one such singleton the rotation just used excludes $p=s$.
Hence $p\ge s+1$ throughout, and the total forces equality.
Every atom is therefore of the form $A_I$. Its letter counts are
\[
   \#a=s+1+s|I|,\qquad
   \#z=1+s|I|+\sum_{x\in I}x .
\]
Equality forces $|I|=u$ and $\sum_{x\in I}x=T$.

Conversely, a feasible partition gives a factorization by
\eqref{eq:construct}. For $d\le s$, view the cyclic word of
$A_I$ as $u$ long $z$-runs separated by $u-1$ gaps $a^s$ and
one gap $a^sza^{s+1}$. Each long run has length greater than $d$.
No window of length $d$ touches two gaps, even on going around
the circle. The windows touching a given gap are determined by
that gap with $d-1$ letters $z$ on each side. The remaining
windows are pure $z$ and their number is determined by the total
length. This proves the common profile assertion. If an explicit
profile is wanted before finding any solution, use any list of
$u$ positive integers summing to $T$, allowing repetitions in
this auxiliary list. Such a list exists since $T\ge u$.
Finally $A_I=A_J$ exactly when $I=J$, by their block coordinates.
The correspondence preserves intersections and distances.
\hfill$\square$

\begin{corollary}\label{c:hard}
For every fixed $k\ge2$, reachability by replacements of at most
$k$ atoms in $\Fac_d(W,b)$ is $\pspace$-complete. Existence is
$\NP$-complete and counting is $\sharpP$-complete under
parsimonious reductions. These assertions hold for each fixed
$d\ge1$ and also for
\[
 d=\lfloor N^{1-\varepsilon}\rfloor
\]
for any fixed rational $0<\varepsilon<1$. One may prescribe the
common profile as part of the input, listing only positive counts.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{t:transfer} to the instances of
Theorem~\ref{t:main}. For fixed $d$ take $s=\max(2,d)$.
For the growing order put $C=2b+2|S|+\sum_{x\in S}x$. For
$s\ge2$ we have $N\le Cs$. Take $s=C^j$ for a fixed positive
integer $j$ with $j\varepsilon\ge1-\varepsilon$. Then
$N^{1-\varepsilon}\le s$. Because the numbers were constructed
in unary, even the expanded word has polynomial length. The
bijection and the profile calculation apply at every order up
to the indicated one. Any prescribed profile in this reduction
can be written in polynomial space and time by enumerating
starting positions in the auxiliary word.

For the upper bounds use the explicit word as input. Least
rotations, Lyndon factorization and the two deletion tests of
Lemma~\ref{l:atom} all take polynomial time. For instance one
can test the Lyndon condition on every substring by comparison
with its suffixes, and find a nonincreasing decomposition by
dynamic programming over successive substring endpoints.
Lyndon coordinates check the product. A sorted list of least
representatives is a canonical certificate with total word length
$N$. Profiles can be compared by sorting the cyclic windows,
without enumerating all binary words. This gives the verification
and counting bounds, and a polynomial-space path search as in
Theorem~\ref{t:main}.
\end{proof}

\begin{example}\label{ex:93}
Take $S=\{1,\ldots,9\}$, $b=3$, $u=3$, $T=15$. The two
equal-size partitions of the required sum are
\[
 \{\{1,5,9\},\{2,6,7\},\{3,4,8\}\},\qquad
 \{\{1,6,8\},\{2,4,9\},\{3,5,7\}\}.
\]
Indeed the part containing $1$ has just these two choices, and
in each case the other two parts are forced. They have distance
three. These are the endpoints of the opening example at $h=-2$.
Its three-move path uses parts of sizes two and four, which the
equal-size condition here excludes. With $s=2$, the product has length $93$, and the common
order-two counts in the order $aa,az,za,zz$ are $(5,4,4,18)$.
No replacement of two atoms can connect the two vertices while
preserving the profile. Throughout, the restriction to the
specified number of atoms and the profile condition is essential
to the definition of the move graph. We draw no conclusion about
paths allowed to leave this set.
\end{example}
\section*{Contributions and AI assistance}
Rui Hao directed the research on equal-sum partitions, local moves and observation through the complex geometry of integers.

ChatGPT and Codex assisted with the proofs, examples, literature review, verification programs, numerical checks and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}